\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx}
\usepackage[dvipsnames]{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,linktoc=all]{hyperref}
\hypersetup{pdftitle={Simple prime divisors at separated scales and algebraic relations among logarithms},pdfauthor={Eren Ercan}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{question}{Question}
\theoremstyle{remark}

\newcommand{\C}{\mathbb C}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\1}{\mathbf 1}
\DeclareMathOperator{\diag}{diag}

\newcommand{\go}[2]{\hyperref[#1]{#2~\ref*{#1}}}
\newcommand{\thm}[1]{\go{#1}{Thm.}}
\newcommand{\prop}[1]{\go{#1}{Prop.}}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\title[Simple prime divisors at separated scales]{Simple prime divisors at separated scales\\ and algebraic relations among logarithms}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{18 December 2026}

\begin{document}
\begin{abstract}
Assume the simple-prime height inequality \textup{(A)} below. For a fixed family of primitive irreducible polynomials evaluated at separated integer scales, we prove that the valuation rows outside a prescribed support contain a square minor of determinant one. For each factor at least $49/375-o(1)$ of its logarithmic size comes from simple primes absent from its peers and all preceding scales. This permits divisibility across scales. We deduce a uniform comparison for signed combinations and, under Schanuel's rank hypothesis, determine the entire ideal of algebraic relations among the logarithms. An unconditional result treats subset-indexed Lucas and Mersenne values.
\end{abstract}
\maketitle
\advance\abovedisplayskip by -1pt
\advance\belowdisplayskip by -1pt
\tableofcontents

\begin{center}
\small
\renewcommand{\arraystretch}{1.16}
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{.272\textwidth}>{\raggedright\arraybackslash}Xl@{}}
\toprule
\textsc{Hypotheses}&\textsc{Conclusion}&\textsc{Result / proof}\\
\midrule
Separated scales, (A) & Unit triangular minor and a simple-prime mass estimate for every factor & \thm{main}\,\textperiodcentered\,\hyperref[pf:main]{p.~\pageref*{pf:main}}\\
Arbitrary real coefficients, (A) & Two-sided comparison of weighted absolute sums & \thm{comparison}\,\textperiodcentered\,\hyperref[pf:comparison]{p.~\pageref*{pf:comparison}}\\
Rational functions, (A) and (S) & All polynomial relations of logarithms follow from affine linear ones & \thm{log}\,\textperiodcentered\,\hyperref[pf:log]{p.~\pageref*{pf:log}}\\
Subset-indexed sequences & Independent logarithms with no height hypothesis & \prop{lucas}\,\textperiodcentered\,\hyperref[pf:lucas]{p.~\pageref*{pf:lucas}}\\
\bottomrule
\end{tabularx}
\end{center}

\section{Specialization along a sequence}

For $X=2^n$ and $Y=2^{n^2}$, one has $X-1\mid Y-1$ for every positive integer $n$. A proof of multiplicative independence that sought a prime of $X-1$ absent from $Y-1$ could therefore never begin. One can instead ask that a prime be absent only from factors at the same scale and below. The resulting triangular matrix suffices even for integral relations.

Fix a finite family and let $n$ tend to infinity. All logarithms are natural unless a base is indicated. Write $\operatorname{supp}(x)$ for the set of rational primes at which a nonzero rational $x$ has nonzero valuation. For a set of primes $S$, put $w(S)=\sum_{p\in S}\log p$.

\subsection{The height hypothesis}
For a number field $K$ put $n_v=[K_v:\Q_p]/[K:\Q]$ at $v\mid p$ and normalize $v(p)=1$. Let $h$ denote the absolute logarithmic Weil height with the maximum norm. For $x\in K^\times$ define
\begin{align*}
 Z(x)&=\sum_{v\ {\rm finite}} n_v\max(0,v(x))\log p,\\
 M_S(x)&=\sum_{\substack{v\mid p,\ p\notin S\\v(1-x)=1}}n_v\log p,\\
 C_K(S)&=1+\sum_{p\in S}\left(1+v_p(24)+\max_{v\mid p}v_p(e_v)\right)\log p ,
\end{align*}
where $e_v$ is the ramification index. The weights over each rational prime sum to one.

\medskip
\noindent\textbf{Simple-prime height hypothesis (A).}
Let $S$ contain $2,3$, the ramified primes of $K$ and the rational primes below the support of $x$. For $x\ne1$ which is nonrational or has some complex embedding outside $[0,1]$, assume
\begin{equation*}\tag{A}\label{eq:height}
 \frac{29}{250}Z(x)\le\frac1{12}h(x)+\frac14 M_S(x)+C_K(S).
\end{equation*}
We use this inequality as a hypothesis, with the constants and valuation normalization displayed here. For the underlying height and local comparison methods see the December editions of \cite{Height,Beal}. The only values of $x$ used below have modulus greater than one at every infinite place.

\subsection{The main statement}
Let $X_j(n)>1$ be integers for $1\le j\le s$. Put $L_j=\log X_j(n)$ and assume
\begin{equation}\label{eq:scales}
 \log(n+2)=o(L_1),\qquad L_j=o(L_{j+1})\quad(1\le j<s).
\end{equation}
Let $S_0(n)$ contain the supports of all the $X_j(n)$ and satisfy $w(S_0(n))=o(L_1)$. Let $F_1,\ldots,F_r$ be distinct nonassociate primitive irreducibles in $\Z[T,U_1,\ldots,U_s]$, each involving at least one $U_j$. Exclude the coordinate factors $U_j$ up to sign. Define
\[
 \ell_i=\max\{j:\deg_{U_j}F_i>0\},\quad
 d_i=\deg_{U_{\ell_i}}F_i,\quad
 b_i=F_i(n,X_1(n),\ldots,X_s(n)).
\]

\begin{theorem}\label{main}
Under \eqref{eq:height}, for all sufficiently large $n$ the $b_i$ are nonzero. There are disjoint sets $\mathcal P_i$ outside $S_0(n)$ such that for $p\in\mathcal P_i$
\[
 v_p(b_i)=1,\qquad v_p(b_l)=0\quad(l\ne i,\ \ell_l\le\ell_i)
\]
and
\begin{equation}\label{eq:mass}
 \sum_{p\in\mathcal P_i}\log p
 \ge\left(\frac{49}{375}-o(1)\right)d_i L_{\ell_i}.
\end{equation}
One may replace $d_iL_{\ell_i}$ by $\log|b_i|$. The matrix of valuation rows outside $S_0(n)$ contains a minor of order $r$ with determinant one.
\end{theorem}

The factor $d_i$ in \eqref{eq:mass} arises by counting every root in its own field before comparing the local contributions. The asymptotic statement fixes the entire list of polynomials. In particular, for the opening example one may take $X_1=2^n$, $X_2=2^{n^2}$ and $S_0=\{2\}$. With $F_1=U_1-1$ and $F_2=U_2-1$, the chosen rows have the form
\[
 \begin{pmatrix}1&v_p(Y-1)\\0&1\end{pmatrix}
 \quad\text{with}\quad v_p(Y-1)\ge1.
\]
The whole first factor divides the second. The determinant is still one. Section~\ref{sec:finite} makes the dependence of the one-variable estimate on degrees and coefficient heights explicit.

\clearpage
\section{A finite estimate in one variable}\label{sec:finite}

For an integral polynomial $F$, let $\|F\|_1$ denote the sum of absolute values of its coefficients.

\begin{lemma}\label{finite}
Let $F=\prod_i F_i\in\Z[U]$ be squarefree over $\Q$, of degree $D\ge1$, with $F(0)\ne0$. The factors are integral of positive degrees $d_i$. Let $X$ be a positive integer, and let $S$ contain all prime divisors of $6X\operatorname{lc}(F)F(0)\operatorname{disc}(F)$. Set
\[
 H_F=\log(2\|F\|_1),\qquad
 C=5+(1+\lfloor\log_2 D\rfloor)w(S).
\]
If $\log X>H_F$, then under \eqref{eq:height} the primes outside $S$ dividing $F_i(X)$ to order one and dividing no other $F_l(X)$ have logarithmic mass at least
\begin{equation}\label{eq:finite}
 d_i\left(\frac{49}{375}(\log X-H_F)-4C\right).
\end{equation}
\end{lemma}

\begin{proof}
For a root $\theta$ of $F$, every conjugate has modulus at most $e^{H_F}$ by the root bound. For a second bound let $P$ be the primitive integral minimal polynomial of $\theta$. The Mahler measure $\mathcal M$ satisfies
\[
 \mathcal M(P)=\exp(\deg(P)h(\theta))\le \mathcal M(F)
 \le \|F\|_1 .
\]
The first inequality follows by multiplicativity and Gauss's lemma, since a nonzero integral polynomial has measure at least one. For the second, integrate $\log|F|$ over the unit circle. Hence $h(\theta)\le H_F$.

Use the field $K=\Q(\theta)$, of degree at most $D$. Outside $S$ the leading and constant coefficients are units and the roots have distinct reductions. Over an unramified extension in which the reduced polynomial splits, its simple roots lift by Hensel's lemma. Thus the root fields are unramified there and $\theta$ is a unit. Since $e_v\le D$ and $1+\log24<5$, we have $C_K(S)\le C$.

Now take $x=X/\theta$. At every infinite place $|x|>1$. Therefore the infinite places contribute zero to $h(x^{-1})$ and
\[
 Z(x)=h(x^{-1})=h(x)\ge\log X-h(\theta).
\]
Substituting in \eqref{eq:height} yields
\[
 M_S(x)\ge4(29/250-1/12)h(x)-4C
 \ge\frac{49}{375}(\log X-H_F)-4C .
\]

Sum this estimate over all $d_i$ roots of $F_i$. For this summation pass to a common splitting field. Above each place the normalized weights add to its original weight, and the valuation normalization is unchanged. At a place over a good prime at most one root can reduce to $X$. If it does so to order one, then $F_i(X)$ has valuation one and all other factors have valuation zero. These integer valuations agree at every place above the same prime. Hence over a given rational prime all contributions from all roots together are at most $\log p$. This proves \eqref{eq:finite}. In particular the ramification cost was charged in the individual root fields.
\end{proof}

\section{Separation and the integral lattice}

\begin{proof}[Proof of Theorem~\ref{main}]\phantomsection\label{pf:main}
A nonzero polynomial in $T,U_1,\ldots,U_j$ eventually evaluates to a nonzero integer. For $j=0$ this is the finite root bound. For the induction, expand in $U_j$. Every specialized coefficient has absolute value bounded by
\[
 \exp\left(O_F\left(1+\log n+\sum_{h<j}L_h\right)\right)
 =\exp(o(L_j)).
\]
The leading coefficient is eventually a nonzero integer by the preceding level. The leading term therefore dominates, proving both the induction and $\log |b_i|=d_i L_{\ell_i}+o(L_{\ell_i})$.

At level $j$ multiply all the factors whose last variable is $U_j$, regarded as polynomials in $U=U_j$. Skip empty levels. Over the fraction field of the preceding polynomial ring these factors are pairwise coprime and separable by Gauss's lemma and characteristic zero. The product has nonzero constant coefficient since coordinate factors were excluded. Its leading coefficient, constant coefficient and discriminant are nonzero polynomials in the lower variables, so each is eventually nonzero.

Specialize those lower variables. The log coefficient norm of the product and the log absolute values of those three integers are $o(L_j)$. Adjoin to $S_0(n)$ their prime supports, the primes $2,3$ and the supports of the values from earlier levels. The total weight of this enlarged set is $o(L_j)$ by \eqref{eq:scales} and the fixed number of factors. Apply Lemma~\ref{finite} at $X_j(n)$ to obtain \eqref{eq:mass}. The exclusions at level $j$ give disjointness from all preceding sets. Different sets at the same level are disjoint by the lemma.

Choose one prime per factor. Order the columns and corresponding rows by increasing level. The square matrix is upper triangular with diagonal entries one. Primes from earlier levels may recur in later columns without changing the determinant.
\end{proof}

\subsection{Rational functions at several times}
For fixed $A\ge2$ an integer, take $X_j=A^{n^j}$. Every $A^{E(n)}$ for $E\in\Z[n]$ of degree at most $s$ is a rational constant times a Laurent monomial in these variables. The same holds for $E(n+h)$ at any fixed integer translation $h$. Factor a finite family of nonzero rational functions of $n$ and such powers, retaining each irreducible factor once. The supports of rational functions of $n$ alone have total logarithmic size $O(\log n)$ for this fixed list. Coordinate powers use only the prime factors of $A$. Include both in $S_0(n)$.

\begin{corollary}\label{rows}
For nonzero labels $Y_a=Z_a\prod_i b_i^{m_{ia}}$ with integer exponents and $\operatorname{supp}(Z_a)\subseteq S_0(n)$, the valuation lattice for sufficiently large $n$ is
\[
 \sum_{p\notin S_0(n)}\Z\,(v_p(Y_a))_a
 =\sum_i\Z\,(m_{ia})_a
\]
under \eqref{eq:height}.
\end{corollary}
\begin{proof}
Taking valuations gives one inclusion. The integral inverse of the triangular submatrix in Theorem~\ref{main} gives the other.
\end{proof}

Thus identities such as $1-X^2=(1-X)(1+X)$ retain their multiplicities even when the different powers are present throughout the sequence.

\section{A uniform comparison for signed coefficients}

The number of available primes in each row also controls cancellation in real linear combinations. The following constants depend on the number of levels and on a chosen fraction of the mass in \eqref{eq:mass}.

\begin{theorem}\label{comparison}
Assume \eqref{eq:height} and the hypotheses of Theorem~\ref{main}. Fix $0<\eta<49/375$ and put $z=(1-\eta)/\eta$. For all sufficiently large $n$ and every real vector $a$,
\begin{align*}
 \frac{\eta}{1+z+\cdots+z^{s-1}}\sum_i |a_i|\log|b_i|
 &\le \sum_{p\notin S_0(n)}
      \left|\sum_i a_i v_p(b_i)\right|\log p\\
 &\le \sum_i |a_i|\log|b_i| .
\end{align*}
\end{theorem}
\begin{proof}\phantomsection\label{pf:comparison}
Set $w_0=0$ and $w_j=(1+\cdots+z^{j-1})/(1+\cdots+z^{s-1})$ for $j\ge1$. Restrict to the disjoint sets $\mathcal P_i$, weighting each contribution in $\mathcal P_i$ by $w_{\ell_i}\le1$. Use the reverse triangle inequality on each set. A column at level $j$ contributes at least $\eta w_j$ times its logarithmic size on its own set. Its total subtractive contribution elsewhere is at most $(1-\eta)w_{j-1}$ times its size, since only earlier sets can see that column. The difference $\eta w_j-(1-\eta)w_{j-1}$ is the claimed constant. The other inequality follows by the triangle inequality and unique factorization.
\end{proof}

\clearpage
\section{Relations among logarithms}

\noindent\textbf{Schanuel's rank hypothesis (S).}
For a finite tuple $z$ of complex numbers assume
\begin{equation*}\tag{S}\label{eq:sch}
 \operatorname{trdeg}_{\Q}\Q(z,\exp z)\ge\dim_\Q\langle z_i\rangle .
\end{equation*}
Here the exponential is coordinatewise. See \cite{Sch} for the rank formulation. We separate this assumption from \eqref{eq:height}.

\begin{theorem}\label{log}
Assume \eqref{eq:height} and \eqref{eq:sch}. For every sufficiently large $n$ the logarithms $\lambda_i=\log|b_i|$ are algebraically independent over
$K_n=\overline{\Q}(\log p:p\in S_0(n))$.
For the labels of Corollary~\ref{rows}, the ideal over $K_n$ of polynomial relations among $y_a=\log|Y_a|$ is generated by the affine linear equations
\[
 \sum_a v_a(y_a-\log|Z_a|)=0,\qquad mv=0,\quad m=(m_{ia}).
\]
If $m$ has rank $r'$, products of at most $k$ of the $y_a$, including the empty product, span a space of dimension $\binom{r'+k}k$. For centered logs and $r'>0$ the homogeneous degree-$k$ dimension is $\binom{r'+k-1}k$.
\end{theorem}
\begin{proof}\phantomsection\label{pf:log}
A rational linear relation among the $\lambda_i$ and the background prime logs becomes an integer multiplicative relation after clearing denominators and exponentiating. The determinant-one minor forces all exponents on the $b_i$ to vanish. Unique factorization settles the remaining prime logs. All their exponentials are algebraic, so \eqref{eq:sch} implies algebraic independence of the entire list.

Write $z_a=\log|Z_a|\in K_n$. The corresponding evaluation on the polynomial ring in indeterminates $V_a$ factors as
\[
 K_n[V_1,\ldots,V_l]\ \longrightarrow\ K_n[W_1,\ldots,W_r]\
 \longrightarrow\ \C,\qquad
 V_a\longmapsto z_a+\sum_i m_{ia}W_i,\qquad W_i\longmapsto\lambda_i ,
\]
where $l$ is the number of labels. The second map is injective. Translate off $z$ and change bases in the two vector spaces to put the first map in rank normal form. It identifies $r'$ variables with independent variables and sends the rest to zero. Its kernel is generated by the eliminated linear coordinates. Translating back gives the asserted affine equations. The changes of coordinates preserve the total-degree filtration. Without the translation they also preserve the grading, giving both dimensions by counting monomials.
\end{proof}

\begin{corollary}\label{nested}
Under the assumptions of Theorem~\ref{log}, at each of finitely many stages take logarithms of absolute values of nonzero rational functions of the latest independent coordinates, with coefficients in the earlier field. Use real values and assume that the divisor vectors of these functions in the latest indeterminates are rationally independent. Then each stage adds its full number of algebraically independent coordinates.
\end{corollary}
\begin{proof}
Exponentiating a cleared rational linear relation gives a product of powers of the new functions equal up to sign to an element of the earlier field, since the previous log arguments are already in that field. Independence of the latest coordinates makes the equality a rational function identity. Taking divisor valuations forces the new coefficients to vanish. The older list is independent. All exponential values belong to the field generated by the previous coordinates and algebraic numbers. Apply \eqref{eq:sch} to the full list, including background prime logarithms, and induct. Distinct translates of an indeterminate give one example at any stage.
\end{proof}

\Needspace{22\baselineskip}
\section{Seven labels and a collision count}

Take $X=2^n$ and $Y=2^{n^2}$. Use the five factors
\[
 X-1,\quad X+1,\quad Y-1,\quad Y-(nX+1),\quad Y+(nX+1)
\]
and add $X^2-1$ and $Y^2-(nX+1)^2$. These labels are eventually positive. The first five factors satisfy the hypotheses of Theorem~\ref{main}. To see this before specialization, the first two are primitive linear polynomials in the first variable, while the final three are monic linear polynomials in the second variable over the lower polynomial ring. Their roots $1$, $nX+1$ and $-(nX+1)$ are distinct there.

\begin{proposition}\label{seven}
Under \eqref{eq:height}, for all sufficiently large $n$ and every $k\ge0$, the number of distinct products of $k$ labels with repetition is
\[
 \binom{k+6}{6}-\binom{k+3}{6}.
\]
\end{proposition}
\begin{proof}
The additional labels are $b_1b_2$ and $b_4b_5$. Equality of products is equality of exponent vectors in $b_1,\ldots,b_5$ by Theorem~\ref{main}. For a difference $u$ of label multiplicities this says
$u_1=u_2=-u_6$, $u_3=0$ and $u_4=u_5=-u_7$. Equality of lengths then gives $u_6+u_7=0$. Thus the kernel is generated by exchanging $(1,2,7)$ and $(4,5,6)$.

Remove the first triple whenever possible by making this exchange. Its multiplicity of label 7 decreases. Two distinct terminal multisets in one fibre would differ by a multiple of the exchange, forcing one of them to contain the first triple. Thus the representatives are the multisets avoiding it. Subtract the count of multisets containing this triple from the total.
\end{proof}

At length three there are 84 multisets and 83 products. The number of ordered pairs of ordered triples with equal product is
\[
 7+42\cdot9+35\cdot36+2\cdot6^2=1717.
\]
The last term counts the two directions of the single extra coincidence. Equivalently these are pairs with equal sums of logarithms. Under \eqref{eq:sch} as well, degree-three products of the seven logarithms span dimension $\binom73=35$ over the background field. This last count concerns multiplication of logarithms.

For $n=4,5,6,7,8,9,10,13$, the numbers of distinct products at lengths zero through eight were
\[
 1,\quad7,\quad28,\quad83,\quad203,\quad434,\quad840,\quad1506,\quad2541.
\]
Direct enumeration also gave 1717 ordered coincidences at length three. These are finite calculations independent of the tail estimate.

\section{Two families of independent logarithms}

\begin{proposition}\label{lucas}
Let $N_1,\ldots,N_m\ge5$ be pairwise coprime odd integers prime to three. Let $D$ be a power of two at least 32. For $J\subseteq\{1,\ldots,m\}$ put $j_J=\prod_{i\in J}N_i$. The $2^m$ logarithms of $L_{Dj_J}$ are rationally independent, where $L_a$ is the Lucas sequence with initial terms $2,1$. The same assertion holds for the logarithms of $2^{Dj_J}+1$. Neither \eqref{eq:height} nor \eqref{eq:sch} is needed.
\end{proposition}
\begin{proof}\phantomsection\label{pf:lucas}
For $a=Dj_J$, take a primitive prime of $F_{2a}=F_a L_a$ in the Fibonacci case, and of $2^{2a}-1$ in the second case. These exist by Carmichael's theorem \cite[Theorem~2.4]{Pong} and the Bang--Zsigmondy theorem \cite{Zsig}, since $2a>12$. The prime divides the indicated term and no term of smaller index. Thus the valuation array after ordering the distinct indices is triangular with nonzero diagonal. Clearing denominators in a linear relation and exponentiating proves the conclusion.
\end{proof}

\Needspace{13\baselineskip}
\subsection{The incidence matrix}
There is also a subset description of this triangularity. For the prime chosen at $I$, the least index of a Fibonacci multiple of the prime, or the order of two, is $2Dj_I$. By the Fibonacci gcd identity or ordinary multiplicative order, the prime divides the term indexed by $J$ precisely when $I\subseteq J$, since all quotients of comparable indices are odd. Writing $p_I$ for this prime and $B_J$ for either family, we obtain, when $D>2\max_i N_i$,
\[
 \big(v_{p_I}(B_J)\big)_{I,J}
 =\diag\big(v_{p_I}(B_I)\big)_I\big(\1_{I\subseteq J}\big)_{I,J}.
\]
To verify the values of the nonzero entries, observe first that $p_I$ cannot divide any $N_i$. Indeed the Fibonacci rank for an odd prime other than five divides $p-1$ or $p+1$ by Frobenius on the two characteristic roots, and the order of two divides $p-1$. The exceptional primes have smaller ranks. The valuations then agree on all containing sets, since increasing an index by a multiplier prime to the selected prime preserves the valuation. For the Lucas case this follows by applying the geometric sum to the two characteristic roots in an unramified extension, and for $2^a+1$ by the odd-power factorization. Thus the diagonal in the displayed factorization is nonsingular.

\subsection{Products of logarithmic coordinates}
Given $q$ independent logarithms as in Theorem~\ref{log}, the variables $v_j=\lambda_j/(1+\lambda_j)$ remain algebraically independent by rational inversion. Hence the $2^q$ squarefree monomials $\prod_{j\in J}v_j$, including one, are linearly independent over the background field.

\Needspace{18\baselineskip}
\section{An open question}
\begin{question}
For fixed $A\ge2$ and scales $X_j=A^{n^j}$, does the determinant-one conclusion of Theorem~\ref{main} hold unconditionally for every fixed family as there, outside any fixed finite prime support containing the prime factors of $A$?
\end{question}
Even the single factor $U_1-1$ asks for the gcd of all retained positive valuations of $A^n-1$ to be one on the entire tail. The proof here uses simple primes in moving root fields, with all earlier levels excluded. The primitive divisors in Proposition~\ref{lucas} suffice for independence but need not have order one.

\bibliographystyle{amsplain}
\bibliography{04-Specialization-at-separated-scales}
\end{document}